\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,needspace}
\usepackage[letterpaper,textwidth=6.2in,textheight=9in,centering]{geometry}
\usepackage[expansion=false]{microtype}

\usepackage{xcolor,tikz,listings}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage{xurl}
\definecolor{ink}{HTML}{16394C}
\definecolor{ocean}{HTML}{036B76}
\definecolor{rust}{HTML}{983E1E}
\definecolor{slate}{HTML}{495766}
\usepackage[pdfencoding=auto,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ocean]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Ce Shen},pdftitle={Exact Timestamp Pruning and Nested Row Provenance with lean-parquet and lean-apache-arrow},
  pdfkeywords={Lean 4, data skipping, SQL nulls, Parquet, Apache Arrow, provenance}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}

\newcommand{\code}[1]{{\small\ttfamily\detokenize{#1}}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\githome}{https://github.com/shencebebetterme}
\tikzset{box/.style={draw=ink,rounded corners=1pt,fill=ink!3,align=center,
  inner sep=5pt,font=\small},arr/.style={-{Stealth[length=4.4pt]},semithick,ink}}
\makeatletter
\renewcommand{\@settitle}{%
  \begin{center}\Large\bfseries\@title\par\end{center}}
\renewcommand{\@setauthors}{%
  \begingroup\centering\normalfont
  \vskip 1em
  {\small\scshape\authors\par}\vskip .35em
  \footnotesize
  \def\address##1##2{##2\par}%
  \def\email##1##2{\href{mailto:##2}{\texttt{##2}}\par}%
  \addresses
  \endgroup
  \global\let\addresses\@empty}
\makeatother
\title[Scan proofs with lean-parquet and lean-apache-arrow]{Exact Timestamp Pruning and Nested Row Provenance\\with \texttt{lean-parquet} and \texttt{lean-apache-arrow}}
\author{Ce Shen}
\address{Beijing Institute of Mathematical Sciences and Applications (BIMSA)\\
Huairou District, Beijing 101408, China}
\email{shence@bimsa.cn}
\date{December 30, 2026}
\keywords{Lean 4, data skipping, SQL nulls, Parquet, Apache Arrow, provenance}
\newcommand{\pq}[2]{\href{\githome/lean-parquet/blob/37e96f3da6a4a5e53770e781884398dc962c0303/#1.lean}{\code{#2}}}
\newcommand{\arw}[2]{\href{\githome/lean-apache-arrow/blob/820932ae8be8b2901b7ad816e5bc03951f316969/Arrow/#1.lean}{\code{#2}}}
\newcommand{\scn}[1]{\href{\githome/LeanFactory/blob/a708d408e0693e8ad2d2c87f77b8b89f6cf98c81/examples/Scan.lean}{\code{#1}}}
\newcommand{\clk}{\operatorname{clk}}
\newcommand{\ev}{\operatorname{eval}}
\newcommand{\ttt}{\mathsf{T}}
\newcommand{\fff}{\mathsf{F}}
\newcommand{\unk}{\mathsf{U}}
\newcommand{\nul}{\mathsf{null}}
\newcommand{\adm}{\mathcal{A}}

\subjclass[2020]{Primary 68Q60. Secondary 68P15, 68V20}
\begin{document}
\begin{abstract}
A columnar scan can lose a result even when the numbers of groups and
rows read are correct. A later flattening step can preserve every child
value while assigning it to the wrong parent. We study both failures
using physical row numbers. For Boolean combinations of raw timestamp
and time-of-day comparisons with SQL nulls, we prove an exact
satisfiability test for signed intervals. One candidate per pair of cuts
suffices, independently of the number of midnights spanned. For $m$
raw and $n$ clock comparisons we construct a minimum test set shared
by every Boolean combination. Its sharp bound is $(m+1)(n+1)$
timestamps and a possible null. We connect skip certificates to ordered Parquet
scans and, on nonnegative inputs, to unique child addresses in nested
Arrow output. Our Lean 4 development composes \texttt{lean-parquet}
and \texttt{lean-apache-arrow} through the \texttt{LeanFactory} scan
client. It changes the skip criterion while preserving the existing
writeback proof. In 32 DataFusion runs the
test certifies 61 of 70 observed skips, up from 54. Seven of the
remaining nine skips lose rows. The other two admit matches absent
from the file. A separate experiment detects four redirected writes
whose payloads are all correct.
\end{abstract}
\maketitle

\section{Two losses of identity}

Consider a file with a nullable timestamp and a physical row number.
At each matching row a second stage reads a list of measurements,
then emits one record per element. A consumer might use the flattened
records to update the measurements in place. It thus needs to know both
which rows passed the filter and where each output belongs. A comparison
of row counts at the first stage and value streams at the second misses
two different errors.

For example, number the rows of Table~\ref{tab:file} from zero. Keep
timestamps earlier than hour 48 whose time of day is 01:00. The file
contains four occurrences of hour 25. The group with hours 23 through
26 straddles midnight. Casting its minimum and maximum to clock times
gives 23:00 and 02:00. An implementation that demands the target lie
between these endpoints, in that order, can skip the group and lose
row 3. The error is documented in Apache DataFusion issue
\#26451~\cite{incident}. The upstream repair excludes this kind of
cast from statistics pruning~\cite{repair}. The incident motivates a
positive question. What \emph{can} the reader decide from bounds,
even across many midnights?

\begin{table}[t]
\centering
\caption{Two observations of the same file in DataFusion 55.0.0.
The guard column labels the atom wrapped in \texttt{IS TRUE}. A dot
denotes a null timestamp. All times in this table are hours since the
epoch.}\label{tab:file}
\small
\begin{tabular}{rrlcll}
\toprule
&&& &\multicolumn{2}{c}{Guard}\\
\cmidrule(lr){5-6}
Group & File rows & Timestamps & Hits & Clock & Raw\\
\midrule
0 & 0--1 & 53, 54                  & & skip & skip\\
1 & 2--4 & 23, 25, 26             & 3 & keep & \textcolor{rust}{skip}\\
2 & 5--8 & $\cdot,\cdot,\cdot,\cdot$ & & skip & skip\\
3 & 9--11 & 25, 25, $\cdot$       & 9, 10 & keep & keep\\
4 & 12--14 & 48, 50, 51           & & skip & keep\\
5 & 15--19 & 24, 25, 26, 27, 28  & 16 & keep & keep\\
6 & 20 & 99 & & skip & skip\\
\midrule
\multicolumn{4}{l}{Rows emitted by the scan leaf} & 11 & 11\\
\bottomrule
\end{tabular}
\end{table}

A second problem arises after a correct scan. Suppose rows 3 and 16
each own four children and the other two matching rows own none.
Within their respective batches, the two lists with children can
both have local parent index zero. Applying those local indices to
the entire filtered column sends eight writes to row 3. Neither
the selected parent list nor the child values need change.

We address these questions in Lean~\cite{lean}. The starting point is
\href{\githome/lean-parquet/tree/37e96f3da6a4a5e53770e781884398dc962c0303}{\texttt{lean-parquet}},
with a sound but sometimes inconclusive skip test, and
\href{\githome/lean-apache-arrow/tree/820932ae8be8b2901b7ad816e5bc03951f316969}{\texttt{lean-apache-arrow}},
with a checked relation between sliced buffers and logical writes. The
existing \scn{Scan} client in \texttt{LeanFactory} relates the libraries
at a common input. Our contribution has three
parts.
\begin{enumerate}
\item We derive and mechanize a complete decision procedure for each
of the three truth values over a specific statistics abstraction
(Theorem~\ref{thm:tight}). It preserves correlations between raw and
clock comparisons. When many queries share the same comparisons,
we compute the smallest set of cells that suffices for all of them
(Theorem~\ref{thm:common}).
\item We prove that the new checker extends the old one and suffices
for the same parent and child conclusions. A reconstruction of the
full scan lets us reuse the old join without changing either library
(Theorem~\ref{thm:join}).
\item We measure the difference between a failed certificate and a
missing row. We also separate wrong query, missing parent and wrong
child address by concrete counterexamples.
\end{enumerate}
The distinction between a file and its abstraction matters throughout.
An interval can permit a witness even if no row stores it.

\subsection{Which modules does a client need?}
A caller interested only in interval reasoning can import
\pq{Parquet}{Parquet}. Its expressions, nullable cells and statistics
are also the inputs to the new decision procedure in \code{Exact.lean}.
The public module \pq{ParquetGroups}{ParquetGroups} adds physical file
positions, group observations and the scan certificate. Neither module
depends on the representation of a list column.

Here \arw{NestedBuffers}{Arrow.NestedBuffers} specifies
how sliced buffers denote lists. \arw{NestedOrigin}{NestedOrigin}
defines the source of a child, and \arw{Nested}{Nested} checks the
observed filtering and flattening stages. These modules do not assume
an upstream pruning algorithm. \scn{Scan} brings the two interfaces
together. Its \code{SameInput} predicate compares data and query before
selection, while \code{Joined} describes the results after both stages.
The supplementary module \code{ExactJoin} changes one premise of this
composition. This separation lets us ask two independent questions.
Can a stronger test justify more skips? Can a downstream consumer still
reason about writes using the same addresses?

\section{Predicates and statistics}\label{sec:model}
\subsection{Time and truth}
Let $D=86\,400\,000\,000$ denote the number of microseconds per day.
Let $I=[-2^{63},2^{63}-1]\cap\Z$. A cell is $\nul$ or a member of $I$.
The two views of a non-null cell $x$ are $x$ itself and
\[
 \clk(x)=x-D\lfloor x/D\rfloor,\qquad 0\leq \clk(x)<D .
\]
Thus $\clk(-1)=D-1$. There is no time zone. The grammar is
\[
  p ::= v\mathbin{\theta} k \mid \operatorname{isNull}
       \mid \neg p \mid p\land p \mid p\lor p,\qquad
  v\in\{\mathrm{raw},\mathrm{time}\},\quad
  \theta\in\{=,{<}\},\quad k\in\Z .
\]
Comparisons on null give $\unk$. A null test is two-valued.
Negation exchanges $\ttt$ and $\fff$ and fixes $\unk$. Conjunction
has decisive value $\fff$, disjunction has decisive value $\ttt$,
and an unknown argument in the absence of a decisive value gives
$\unk$. A \texttt{WHERE} clause selects exactly $\ttt$.
In \pq{Parquet}{Parquet.eval}, both cells and truth values use
\code{Option}, over \code{Int} and \code{Bool}, respectively.

The engine experiment uses a sublanguage with two parameters,
\begin{equation}\label{eq:query}
 Q_{b,t}(x)=(x<b)\land(\clk(x)=t),\qquad b\in I,\quad 0\leq t<D .
\end{equation}
In SQL the clock test uses \texttt{Time64(Nanosecond)}. The Lean
model multiplies both sides by $1000$ \emph{after} taking the
remainder. This is injective on the clock range. For arbitrary
three-valued $R,T$, both
$(R\ \texttt{IS TRUE})\land T$ and $R\land(T\ \texttt{IS TRUE})$
pass precisely when $R=T=\ttt$. This is a statement about selection.
For $R=\unk,T=\ttt$ the two truth values differ.
\pq{ParquetGroups}{guard_where} and
\pq{ParquetGroups}{filterSQL_eq} establish the corresponding filter
identities. Moving the guard exposes different atoms to the pruning
logic in the plans of Table~\ref{tab:file}.

\subsection{What the metadata says}
A summary $s$ consists of two possibility flags $n_s,d_s$, for null
and data, and optional inclusive integer bounds. Let $[L,H]$ be
the intersection of the bounds with $I$, using all of $I$ if
bounds are absent. An inverted interval denotes the empty set.
The permitted cells are
\[
 \adm(s)=\{\nul\mid n_s\}\ \cup\
          \{x\in I\mid d_s,\ L\leq x\leq H\}.
\]
In a file replay a known null count is checked against the group.
A zero count excludes null, a count equal to the group size excludes
data, and an absent count permits both. Every recorded cell must be
covered, the endpoints must be ordered and representable when
present, and all non-null cells must fit in $I$.
The test below consumes only $s$. It cannot use the row count to
deduce that two extremal values must exhaust a two-row group.
This is a deliberate limit on the meaning of completeness.

The library's \pq{Parquet}{possible} computes necessary conditions
separately for the outcomes $\ttt$ and $\fff$. For example, a true
conjunction needs two possibly true arguments. A false conjunction
needs at least one possibly false argument. Negation exchanges
the two requests. Raw comparisons use interval arithmetic. Clock
comparisons project the endpoints on a single day and discard the
bound across days. The theorem \pq{Parquet}{possible_sound} justifies
ruling out an outcome whenever its condition fails.

There are two sources of imprecision. First, on $[D-1,D+1]$ the
clock can never equal $2$, but the projection drops its bound.
Second, on $[0,2]$ both $x<1$ and $\clk(x)=2$ are possible although
their conjunction is impossible. Restoring the exact clock range
alone would leave the second example unresolved.

\section{A finite test for all three outcomes}

For the special query \eqref{eq:query}, the first integer at least
$L$ with the required clock time is
\begin{equation}\label{eq:direct}
      z=L+((t-L)\bmod D).
\end{equation}
Indeed the offset is nonnegative and strictly less than $D$, and
every other solution differs by a multiple of $D$. A data match is
possible exactly when $d_s$, $z\leq H$ and $z<b$. We use this formula
as an independent check in the experiment. Extending it one conjunction
at a time would require distributing disjunctions and accounting for
unknowns. We instead find points at which every atomic observation is
preserved simultaneously.

\subsection{Cuts}
For a predicate $p$, let $R$ and $C$ collect the raw and clock cuts,
respectively. A comparison $v<k$ contributes $k$ to the list for
its view. For $v=k$ include both $k$ and $k+1$. For any list of
cuts $S$ write
\[
    y\sim_S x
    \quad\Longleftrightarrow\quad
        \forall a\in S,\ (a\leq x\ \Longleftrightarrow\ a\leq y).
\]
The two coordinates are on the same side of every cut.

\begin{lemma}[Cut preservation]\label{lem:cut}
If $y\sim_R x$ and $\clk(y)\sim_C\clk(x)$ then
$\ev(y,p)=\ev(x,p)$ on non-null cells.
\end{lemma}
\begin{proof}
For a cut $a$, the tests $a\leq x$ and $a\leq y$ agree in the
corresponding view. The cut $k$ handles $<k$. Equality is the
conjunction of $\geq k$ with the failure of $\geq k+1$.
A null test is false at both points. For a compound expression restrict
the two cut hypotheses to the sublists of each argument and apply
congruence to the relevant truth operation. This is
\code{Exact.same_eval}.
\end{proof}

\subsection{Choosing one of two days}
Adjoin seeds to get lists $R_0=(L,R)$ and $C_0=(0,C)$.
For $r\in R_0$ let $q=\lfloor r/D\rfloor$, $c=\clk(r)$ and put
$h_*=\max\{a\in C_0\mid a\leq c\}$. For $h\in C_0$ generate
\begin{equation}\label{eq:candidate}
    y(r,h)=
    \begin{cases}
       r & h=h_*,\\
       qD+h & c<h,\\
       (q+1)D+h & h<h_* .
    \end{cases}
\end{equation}
One can think of $r$ as the entry into a raw interval. For each
valid clock interval we ask when it will next be seen, counting the
moment of entry itself. The current interval gets $r$, later intervals
get their start on the same day and earlier intervals get their start
on the following day. For an out-of-range $h$ the formula may just
supply an extra point. Filter candidates by membership in $\adm(s)$, including the
signed range check. Add $\nul$ when allowed. The candidate list
$G(s,p)$ need not be sorted or duplicate-free. Candidates can be formed
outside $I$ because the intermediate arithmetic uses Lean integers.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.88cm,y=.84cm,font=\small]
\foreach \off in {0,6}{
  \draw[ink!50] (\off,0)--(\off,3.05);
  \draw[ink!14,fill=ink!3] (\off,0) rectangle +(6,3);
  \draw[slate!70,dashed] (\off,1.04)--++(6,0);
}
\draw[->,ink] (0,0)--(12.33,0) node[right] {$x$};
\draw[->,ink] (0,0)--(0,3.38) node[above] {$\clk(x)$};
\foreach \a in {0,6}{
  \draw[ink,line width=.9pt] (\a,0)--++(6,3);
  \draw[ink,fill=white] (\a+6,3) circle (1.9pt);
  \fill[ink] (\a,0) circle (1.9pt);
}
\node[left] at (0,1.04) {$h$};
\draw[rust,dashed] (0,2.18)--(12,2.18) node[right] {$h_*$};
\node[below] at (0,0) {$qD$};
\node[below] at (6,0) {$(q+1)D$};
\node[below] at (12,0) {$(q+2)D$};
\foreach \x/\y/\cap in {4.88/2.44/{r},8.08/1.04/{y},9.26/1.63/{x}}{
  \draw[ocean,densely dotted] (\x,0)--(\x,\y);
  \fill[ocean] (\x,\y) circle (2.45pt) node[above left=1pt] {$\cap$};
}
\draw[decorate,decoration={brace,amplitude=3pt},rust] (9.26,-.67)--(4.88,-.67)
 node[midway,below=3pt] {no intervening raw cut};
\end{tikzpicture}
\caption{The third case in~\eqref{eq:candidate}. The horizontal cut
above $\clk(x)$ and below $\clk(r)$ separates two clock intervals.
The point $y$ reaches the interval of $x$ just after the next midnight.}
\label{fig:cuts}
\end{figure}

\begin{theorem}[Exactness for the interval abstraction]\label{thm:tight}
For any summary $s$, predicate $p$ and $w\in\{\ttt,\fff,\unk\}$,
\[
  (\exists z\in G(s,p),\ \ev(z,p)=w)
    \quad\Longleftrightarrow\quad
  (\exists x\in\adm(s),\ \ev(x,p)=w).
\]
Let $m$ and $n$ count raw and clock comparison occurrences and
$e$ and $f$ count the equalities among them, respectively. The
unfiltered list, including null, has $1+(m+e+1)(n+f+1)$ cells.
\end{theorem}
\begin{proof}
Every point tested is admissible. Conversely, a null witness appears
directly. For any non-null witness $x$ take
\[
 r=\max\{a\in R_0\mid a\leq x\},\qquad
 h=\max\{a\in C_0\mid a\leq\clk(x)\}.
\]
The seeds ensure existence. Let $y=y(r,h)$. We first show
$r\leq y\leq x$. If $h=h_*$ this follows from $y=r$.
If $h>c$ then $y>r$ but $y$ cannot exceed $x$, since $x$ lies
on day $q$ or later and $\clk(x)\geq h$. If $h<h_*$ then
$\clk(x)<h_*\leq c$ by maximality of $h$. Thus $x$ lies on
day $q+1$ or later and $r<y\leq x$, as in Figure~\ref{fig:cuts}.

It follows that $y$ is in $[L,H]$ and $y\sim_R x$. In the first
case the clocks at $r$ and $x$ have the same last cut. Their
\emph{order} need not agree with the order of $r$ and $x$.
In the other two cases $\clk(y)=h$. Thus $\clk(y)\sim_C\clk(x)$
in all cases and Lemma~\ref{lem:cut} applies. Counting one cut per
comparison, a second per equality, both seeds and one candidate per
pair gives the stated length after adjoining null.
\end{proof}

The following declarations from \code{anc/Exact.lean} give the
computational interface. Here \code{grid} builds the unfiltered list
in \eqref{eq:candidate}. The notation in the last line coerces Boolean
success to a proposition.
\begin{lstlisting}
def tight (s : Stats) (want : Truth) (p : Expr) : Bool :=
  (none :: (grid s p).map some).any fun z =>
    domain s z && eval z p == want

theorem tight_iff {s : Stats} {p : Expr} {w : Truth} :
    tight s w p $\leftrightarrow$ $\exists$ z, domain s z $\land$ eval z p = w
\end{lstlisting}
The Lean proof uses \code{last_cut} for the two maxima and
\code{representative} for the day split. The latter calls
\code{aligned}, which tests whether $0\leq h\leq c$ and every
clock cut at most $c$ is at most $h$. This implements the $h=h_*$
test on $C_0$. The lemma \code{size} counts the unfiltered pairs
in terms of the two list lengths. For fixed-size constants we spend
$O((m+1)(n+1)|p|)$ time even with a linear scan for alignment and a
full evaluation of $p$ per point. This bound includes constructing the
two cut lists. It makes no assertion about query engine speed.

\subsection{A query that distinguishes the interfaces}
Consider the first two microseconds of the epoch and a clock reading
of three microseconds after midnight. For a group spanning just over a
day the two atoms are separately possible. Listing~\ref{lst:interval} uses
only the published library. The fields of \code{Stats} record whether
nulls and values may occur, followed by the optional bounds.
\begin{lstlisting}[float=htbp,caption={Separate witnesses for the two comparisons (\texttt{IntervalClient.lean})},label={lst:interval}]
import Parquet
open Parquet

def span : Stats := $\langle$false, true, some $\langle$0, 86400000001$\rangle$$\rangle$
def early : Expr := .cmp .raw .lt 2
def tick : Expr := .cmp .time .eq 3
def both : Expr := .conj early tick

example : eval (some 0) early = some true := by decide
example : eval (some 3) tick = some true := by decide
example : possible span true both = true := by decide
\end{lstlisting}
The positive answer to \code{possible} leaves the scan obligation
open. The witnesses 0 and 3 need not be the same timestamp. Listing~\ref{lst:exact} uses the same values of \code{span} and \code{both}.
\begin{lstlisting}[float=htbp,caption={Excluding a joint witness (\texttt{ExactClient.lean})},label={lst:exact}]
import IntervalClient
import Exact
open Parquet Exact

theorem excluded : tight span (some true) both = false := by decide

theorem noHit (z : Cell) (h : domain span z) :
    eval z both $\ne$ some true := by
  intro e
  have hit : tight span (some true) both :=
    tight_iff.mpr $\langle$z, h, e$\rangle$
  exact Bool.false_ne_true (excluded.symm.trans hit)
\end{lstlisting}
Now the closed computation \code{excluded} proves a statement about
all cells via \code{tight_iff}. The hypothesis \code{domain span z}
is the obligation that connects a row of an actual file to its metadata.
A proof about statistics alone would leave that obligation outstanding.

\subsection{A minimum set shared by many queries}
The grid preserves comparisons individually. This matters when
several queries recombine the same simple conditions. There is also
some redundancy. For example the cut intervals below and above a
single equality give the same false result.

Fix the comparisons in $p$. Allow any finite expression $q$ using
these comparisons, the null test and the three connectives, with
repetition allowed. A \emph{profile} is either a null symbol or the
pair of Boolean vectors giving the raw and clock comparison results
in their respective occurrence orders. A set is \emph{complete}
if testing its cells for each $q$ recovers exactly the outcomes
attainable on $\adm(s)$.

\begin{theorem}[Common test set]\label{thm:common}
Retaining one cell of $G(s,p)$ per distinct profile yields a smallest
complete set. It has at most $(m+1)(n+1)$ non-null cells and one
additional cell if null is allowed. The bound is attained for some
comparisons whenever $\adm(s)$ contains null and every integer of
$[0,(m+1)D-1]$, with $0\leq n<D$.
\end{theorem}
\begin{proof}
The construction in Theorem~\ref{thm:tight} realizes every admissible
profile. Structural induction shows that a profile determines the value
of each allowed $q$. Conversely, a non-null profile is singled out by
the conjunction of $\neg\operatorname{isNull}$ with one literal per
comparison, negating the false ones. The null profile has its own
test. Omitting a realizable profile would lose the true outcome of its
test. Even an oracle for the existence of a \texttt{WHERE} match on
these queries needs all the profiles if it works solely by testing a
common set of cells.

For one view with $u$ strict thresholds and $v$ equality tests, at
most $v$ vectors arise where some equality holds. Elsewhere every
equality is false and the last crossed strict threshold, or the
absence of one, determines the vector. This contributes at most
$u+1$ further vectors. Multiplication of the two bounds proves the
claim for non-null cells. For attainment take raw tests $x<jD$
for $1\leq j\leq m$ and clock tests $\clk(x)<k$ for $1\leq k\leq n$.
The points $aD+b$ with $0\leq a\leq m$, $0\leq b\leq n$ have
distinct profiles, since their two parts recover $a,b$. Null is
distinguished even if there are no comparisons.
\end{proof}

In \code{anc/Profiles.lean}, \code{common_spec} gives the profile
cover and upper bound, \code{common_iff} transports outcomes to a
new expression, and \code{common_min} proves necessity using the
characteristic tests. For the lower bound \code{sharp} indexes the
points by quotient and remainder modulo $n+1$. The executable
\code{common} keeps the last occurrence of each profile using a
quadratic list scan. This is a reference construction. Its
minimality concerns the number of retained cells. Preprocessing
can itself require many comparisons. A single expression can require much less work,
as~\eqref{eq:direct} illustrates.

\begin{corollary}\label{cor:skip}
If the library excludes $\ttt$ or $\fff$, so does \code{tight}.
For a decision using $s$ alone, refusal to skip when
\code{tight} finds $\ttt$ is necessary for soundness over every
permitted cell.
\end{corollary}
\begin{proof}
An admissible witness is covered in the sense required by
\code{possible_sound}. A true witness also contradicts any proposed
universal exclusion. The first implication is \code{Exact.refines}.
\end{proof}

\section{From a skip certificate to a child address}
\subsection{Number before filtering}
Let $G_0,\ldots,G_{u-1}$ be consecutive groups. The file ID of
local row $j$ in $G_i$ is
\[
  f(i,j)=\sum_{a<i}|G_a|+j .
\]
Numbering after skipping would compress the coordinate system.
The replay compares the physical ID column with this numbering,
checks ordinals and offsets, and verifies that the scan stream is
the ordered concatenation of the kept groups. The library theorems
\pq{ParquetGroups}{layout_numbers} and \pq{ParquetGroups}{unique_owner}
justify the numbering and disjointness of ID ranges.

Write $P$ for the numbered stream, $P_K$ for its restriction to groups
in $K$, and $F_p$ for stable selection by $p$. Under consistent
statistics we impose the following obligation per group,
\begin{equation}\label{eq:skip}
      i\in K\quad\lor\quad
      \neg\operatorname{tight}(s_i,\ttt,p).
\end{equation}
Retaining a group is always permitted.

\begin{lemma}[Ordered selection]\label{lem:scan}
For any predicate in Section~\ref{sec:model}, consistent groups
satisfying \eqref{eq:skip} give $F_p(P_K)=F_p(P)$.
\end{lemma}
\begin{proof}
Selection distributes over concatenation. A skipped group contributes
the empty list since every stored row is admissible and a selected
one would contradict Theorem~\ref{thm:tight}. A retained group
contributes the same list on both sides. Induct over groups.
The Lean theorem \code{Exact.compose'} works even before the IDs are
identified with physical positions.
\end{proof}

A trace $p$ of the two-atom query is \emph{coherent} when layout,
summary checks and the observed kept stream agree, both pruned and
full results agree with filtering their own inputs, and the independent
reference result agrees with the full one. This includes checks of
the plan counters. In particular, coherence permits a pruned result
different from the full one.
\code{Exact.accept'} conjoins coherence with \eqref{eq:skip}.
\code{Exact.extends_accept} proves acceptance of every previously
accepted trace. Lemma~\ref{lem:scan} gives
$p.\mathrm{hits}=p.\mathrm{expected}$ and equality of the selected
pair streams under either guard (\code{Exact.hits}). No equality
between the pruned and full outputs is supplied as an input.

\subsection{What is a nested write?}
The Arrow side represents a nullable list of nullable structs, each
with one nullable signed 16-bit field. The logical types are
\begin{lstlisting}
abbrev Child := Option (Option Int)
abbrev Row := Option (List Child)
\end{lstlisting}
A null list can span physical children that must be hidden.
A null struct occupies a child position but hides its field. A
present struct with a null field also occupies a position and is
distinct from a null struct. The adapter supplies windows, offsets,
validity bits and field bytes. A sliced struct field may already
have an offset of its own.
\arw{NestedBuffers}{Chunk.physical_eq} relates reading a window to
its logical list, and \arw{NestedBuffers}{Structs.read_eq} does the
same for children.

The checker relates the mask to the predicate, the filtered column
to the mask, and the delivered values and addresses to expansion of
the filtered rows. These equalities are checked separately across
potentially different chunk boundaries. The theorem
\arw{Nested}{check_iff} characterizes success by a proposition
\code{Writeback}. An origin $o=(f,i,j)$ stores the file ID, group
and local row. An owner is $(o,k)$, with $k$ the slot in the
original list. Its write address is $(o.f,k)$.
A correct trace preserves parents with no children, orders addresses
strictly by file and slot, and gives both directions of the
correspondence between a child and its source.

\subsection{A shared input and a replacement proof}
The scan supports signed timestamps. The nested client uses
nonnegative timestamps. The common domain is specified by
\scn{SameInput}. Lifting every present Arrow timestamp to $\Z$
must give the same list of lists, preserving nulls, duplicates and
group boundaries. Both query parameters must agree under the lift.
No masks, results or child owners occur in this relation.
Let $A[f]$ denote the optional row at file position $f$ in the
logical Arrow input. We write $A[f]=\mathrm{someList}(c)$ when
the row exists and is a present list $c$, possibly empty.

\begin{theorem}[Selected parents and unique child writes]\label{thm:join}
Let $p$ be a Parquet observation and $a$ a nested Arrow observation.
Assume \scn{SameInput} holds, \code{Exact.accept'} succeeds on $p$
and \code{Trace.check} succeeds on $a$. Then
\begin{enumerate}
\item the list of selected Arrow file IDs is $p.\mathrm{hits}$,
including parents with empty or null lists,
\item the delivered addresses have no duplicates, and
\item a write of $v$ to $(f,k)$ occurs if and only if
\[
    f\in p.\mathrm{hits}\quad\land\quad
    \exists c,\ A[f]=\mathrm{someList}(c)\ \land\ c[k]=v ,
\]
where the last equality requires an in-range slot even for a null $v$.
\end{enumerate}
\end{theorem}
\begin{proof}
The existing client \scn{join} proves this conclusion with the older
sufficient skip condition. It identifies parent lists using agreement
of selection on the common domain. The strict order theorem
\arw{Nested}{Writeback.order} implies uniqueness after projecting
to file and slot. The two directions of
\arw{NestedOrigin}{origin_iff} recover membership.

We cannot simply feed the stronger decision procedure to that
theorem. Instead form $\widehat p$ from $p$ by keeping all groups,
using their concatenation as the scan, taking its counters from the
recorded unpruned run, and using the recorded baseline for hits.
Coherence of $p$ gives coherence of $\widehat p$. Every group is
kept, so the old obligation holds vacuously
(\code{Exact.accepts_full}). The input and query have not changed.
Apply \scn{join} to $\widehat p$ and $a$. By Lemma~\ref{lem:scan}
and the old soundness theorem for $\widehat p$,
\[
     p.\mathrm{hits}=p.\mathrm{expected}
       =\widehat p.\mathrm{expected}=\widehat p.\mathrm{hits}.
\]
The conclusion depends on $p$ only through its hits. Substitution
proves the result, as formalized in \code{ExactJoin.lean}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small]
\node[box,minimum width=3.05cm] (p) at (0,2) {numbered groups\\$p$, kept set $K$};
\node[box,minimum width=3.05cm] (f) at (0,0) {all groups\\$\widehat p$};
\node[box,minimum width=3.35cm] (w) at (7.8,0) {checked masks, lists\\and flattened writes};
\node[box,minimum width=3.35cm] (a) at (7.8,2) {nested input $a$\\and query};
\node[box,draw=ocean,fill=ocean!4,minimum width=5cm] (t) at (3.9,-1.75)
  {parents $=p.\mathrm{hits}$\\unique $(f,k)$ and child lookup};
\draw[arr] (p) -- node[right,font=\footnotesize]{same hits} (f);
\draw[arr] (a) -- node[right,font=\footnotesize]{check} (w);
\draw[ink,dashed] (p) -- node[above,font=\footnotesize]{timestamps and query}
 node[below,font=\footnotesize]{agree before selection} (a);
\draw[arr] (f.south) |- (t.west);
\draw[arr] (w.south) |- (t.east);
\end{tikzpicture}
\caption{The existing join consumes the all-groups observation and
the nested trace. The new skip proof transports its conclusion to
the actual scan. The dashed line is a checked input equality.}
\label{fig:compose}
\end{figure}

\subsection{Changing the Arrow chunk boundaries}\label{sec:rechunk}
Listing~\ref{lst:write} applies the composition in Figure~\ref{fig:compose}. An application
may receive the same logical list column split into different chunks.
Suppose both deliveries pass their Arrow checks and refer to the same
accepted scan. A consumer that looks up a write by file position and
slot should obtain the same answer from either trace. It need not
compare physical offsets or chunk numbers.
\begin{lstlisting}[basicstyle=\footnotesize\ttfamily,float=htbp,caption={Preserving writes under rechunking (\texttt{WriteClient.lean})},label={lst:write}]
import ExactJoin
open Arrow.Nested Scan

def writes (a : Trace) (i k : Nat) (x : Child) : Prop :=
  $\exists$ o : Origin, o.file = i $\land$ ((o, k), x) $\in$ a.delivered

theorem rechunk {p : FileRun} {a b : Trace}
    (ok : Exact.accept' p) (sa : SameInput p a) (sb : SameInput p b)
    (ha : a.check) (hb : b.check)
    (rows : a.source.flatMap Chunk.logical =
            b.source.flatMap Chunk.logical)
    (i k : Nat) (x : Child) :
    writes a i k x $\leftrightarrow$ writes b i k x := by
  unfold writes
  rw [(Exact.join sa ok ha).lookup, (Exact.join sb ok hb).lookup, rows]
\end{lstlisting}
The proof uses the two lookup equivalences on the same file IDs,
then rewrites the logical source column. The equality \code{rows}
is essential. \code{SameInput} fixes the timestamp column and query,
but says nothing about the measurements stored in the list column.
The conclusion is pointwise membership. The separate \code{unique}
field rules out duplicate addresses. In particular the statement
also applies when the value \code{x} is a null child.

\section{Evaluation}\label{sec:eval}
\subsection{Differential scans}
We used PyArrow 27.0.0 to write 21 rows in seven groups of three.
Let $H_1=D/24$ and let $\bot$ stand for a null cell. The groups, in
microseconds, were
\[
\begin{array}{rl@{\qquad}rl}
0&[-D,-D+1,\bot] &1&[-H_1,-1,0]\\
2&[1,1,\bot] &3&[23H_1,D,D+1]\\
4&[D+H_1,2D,2D+1] &5&[\bot,\bot,\bot]\\
6&[3D,4D+H_1,5D-1]. &&
\end{array}
\]
This signed-time experiment is separate from Table~\ref{tab:file}.
We used the library's differential workload and varied four factors.
Statistics were present or absent, the guard was on either atom,
$b\in\{0,2D+1\}$ and $t\in\{0,1,H_1,D-1\}$. The full Cartesian
product gives 32 runs. We measured one partition and one file in
DataFusion 55.0.0, with page-index pruning and reader-side row
filtering disabled. We executed the physical source separately to
observe its emitted $(\mathrm{id},\mathrm{timestamp})$ pairs. The
full plan had to agree on the displayed plan and relevant counters.
We compared a run with pruning off to DuckDB 2.0.1 on the full table.

For each trace we regenerated a Lean literal, checked coherence and
reduced both tests on every group in the kernel. The independent
Python calculation used \eqref{eq:direct}. The old decisions also
had to agree with the command-line auditor. The unit of evidence
in Table~\ref{tab:runs} is one occurrence of a group in a run.
These deliberately reused data yield counts, with no independence
assumption or estimated population failure rate.

\begin{table}[t]
\centering
\caption{Pruning on the signed workload. Open cases are observed
skips whose safety the indicated checker cannot establish. The last
three columns count groups that could be skipped using the old test,
the exact interval test or inspection of every actual row.}
\label{tab:runs}
\small
\setlength\tabcolsep{5pt}
\begin{tabular}{llrrrrrrrr}
\toprule
&&&&\multicolumn{2}{c}{Open}&\multicolumn{1}{c}{Lost}&
\multicolumn{3}{c}{Skippable}\\
\cmidrule(lr){5-6}\cmidrule(lr){8-10}
Stats & Guard & Runs & Skips & Old & Exact & rows & Old & Exact & File\\
\midrule
Off & Either &16&0&0&0&0&0&0&88\\
On & Clock &8&28&0&0&0&35&42&44\\
On & Raw &8&42&16&9&7&35&42&44\\
\midrule
All &&32&70&16&9&7&70&84&176\\
\bottomrule
\end{tabular}
\end{table}

The old test accepts 24 complete runs. The exact test accepts 27.
Each of the remaining five actually loses a row, with seven losses
in total. The coincidence at run level hides a difference at group
level. At $b=2D+1$, $t=D-1$, and with the raw guard, the scan skips
groups 1, 3 and 4 among others. Group 1 stores $-1$, a match. The
bounds of group 3 contain $D-1$, and those of group 4 contain $2D-1$,
but neither value is stored. Consequently the test must leave both
of these skips open. Conversely, at $b=t=0$ group 1 crosses a
midnight yet the first admissible midnight is precisely zero, which
fails the strict cutoff. The new test certifies this skip.

The last three columns consider the alternative of applying the tests
to \emph{all} groups. With statistics the exact rule certifies 84 of
88 groups empty of matching rows. Without statistics, each summary
permits a sufficiently early match and both methods certify zero.
Selective certification is useful only when there is information to
exploit.

\subsection{Beyond the two-atom query}
To exercise negation, disjunction, null tests and both views,
\code{Outcomes.lean} compares \code{tight} with direct enumeration.
For $d\in\{-D,0,D\}$, lower endpoints run from $d-6$ to $d+6$ and
interval widths from zero to nine. Data are allowed and nullability
varies independently. Sixteen expressions per setting include
$\neg(\clk(x)<2\lor\clk(x)=D-1)$ and a conjunction requiring
a null cell and the negation of an equality. The $3\cdot13\cdot
10\cdot2\cdot16\cdot3=37\,440$ outcome tests all agree, with
20,949 feasible. The old test admits 900 additional true outcomes
and 444 additional false outcomes.

For the same $12\,480$ expression and summary pairs we also compared
the distinct profiles obtained by direct enumeration with
\code{common}. The grids generated $75\,660$ candidates including
nulls. Of these $32\,142$ were admissible and $25\,890$ were retained.
In each case the retained profiles covered exactly the enumerated set
without duplicates. We checked the attaining family on the full domain
for all $0\leq m,n\leq4$. These tests exercise witness generation
independently of the grid, using the same evaluator. They do not
validate the SQL translation.

\subsection{Putting the stages together}
On the file in Table~\ref{tab:file} the Arrow adapter adds a
deterministic list column. Row 9 has a null list masking a nonempty
span and row 10 has a present empty list. Rows 3 and 16 each contain
the same four children, namely a field with value $25$, a null struct,
a present struct with a null field, and a field with value $-25$.
There are seven input row groups, six list chunks and four mask chunks.
Table~\ref{tab:faults} records the results. The alternate query uses
$b=52H_1$ and $t=0$.

\begin{table}[t]
\centering
\caption{Paired observations on the nonnegative file. The first two
pairs succeed. The last three isolate different failed conditions.
Numbers in the middle columns are ordered file IDs.}\label{tab:faults}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Pair & Scan hits & Arrow parents & Outcome\\
\midrule
01:00 & 3, 9, 10, 16 & 3, 9, 10, 16 & Eight writes\\
00:00 & 12, 15 & 12, 15 & Five writes\\
Crossed & 3, 9, 10, 16 & 12, 15 & Query mismatch\\
Pruned & 9, 10, 16 & 3, 9, 10, 16 & Missing row 3\\
Redirected & 3, 9, 10, 16 & 3, 9, 10, 16 & Repeated addresses\\
\bottomrule
\end{tabular}
\end{table}

For the redirected case we deliberately gathered owners from the
whole table using batch-local parent indices. This is an application
error in the control. It requires no defect in Arrow. The last four
writes repeat $(3,0),\ldots,(3,3)$ instead of writing $(16,0),\ldots,
(16,3)$. The Lean counterexamples \scn{crossed}, \scn{pruned} and
\scn{wrong_parent} each prove failure of the conclusion, beyond
failure of a sufficient check. We regenerated all six input
certificates. The new proof also derives rejection of the lost-row
trace directly from the mismatch of hit lists.

We ran the Arrow library's additional nested differential suite on
PyArrow 27.0.0. It replayed the three recordings and 35 additional
cases, of which 23 passed and 12 were refused. The 22 reference
files contain 691 children. Eight deliberately misindexed gathers
redirected 58 tags. These are unit and differential tests on a fixed
schema. No throughput comparison follows from them.

\section{Position among existing approaches}
\paragraph{Skipping as a sound filter.}
Parquet organizes column chunks into row groups with metadata available
to the reader~\cite{parquet}. The clause condition of Ta-Shma et
al.~\cite{skipping} already captures the central safety implication
that one matching record forces retention of its object. Their design
supports extensible index types and user-defined functions. We
specialize to one interval, a null abstraction and one periodic view
in order to prove the converse at the level of permitted cells. The
converse would fail for the actual contents, as Table~\ref{tab:runs}
demonstrates. Mechanized Presburger quantifier elimination predates
this use~\cite{cooper}. Our arithmetic fragment embeds in it, with
the remainder specified by quotient and bounds. The special grid
avoids iterating over the residues of a day and has a direct proof
over the library's three-valued evaluator.

\paragraph{Predicate abstraction.}
Identifying points by a fixed vector of predicate values is the
classical idea of predicate abstraction~\cite{graf}. Enumerating
feasible Boolean valuations and finding test inputs for them is
also an application of All-SMT~\cite{allsmt}. The characteristic
test in the minimality proof is a conjunction describing just such
a valuation. Our specific result is that one periodic and one ordered
view admit the short construction~\eqref{eq:candidate} and the sharp
product bound, even when the number of periods in the interval is
large and equalities disconnect the classes.

\paragraph{Query semantics and engine evidence.}
HoTTSQL~\cite{hott} verifies relational rewrites. Ricciotti and
Cheney~\cite{nulls} formalize SQL with nulls. Logos~\cite{logos}
addresses ordered, duplicate-sensitive rewrites. Our equivalence
between guard placements is intentionally elementary. Its role is
to provide two semantically matched observations of physical pruning.
The differential idea is related to NoREC~\cite{norec}, which
constructs less optimized reference queries to detect logic bugs.
GenDB-V~\cite{gendb} uses Verus to verify generated specialized
database implementations. Here the engines are external. We prove a
conditional statement about ordered traces and an unconditional
statement about the summary decision procedure. The particular
timestamp bug was reported and fixed upstream~\cite{incident,repair}
before this study.

\paragraph{Nested data and provenance.}
Dremel~\cite{dremel} develops columnar processing of nested records.
Arrow specifies the offsets and validity information on which our
nested observation depends~\cite{arrow}. In the terminology of
Buneman, Khanna and Tan~\cite{where}, the child question is close
to where-provenance. It has a stronger operational requirement for
writes here. Even indistinguishable values must have distinct
destinations, and a parent with no children must remain observable.
The bridge in Figure~\ref{fig:compose} composes these obligations
with the exact timestamp test. It does not implement general
provenance for joins, grouping or aggregation.

\section{Artifacts and limits}
The source archive contains the new modules, drivers and per-case
counts. The versioned dependencies are
\href{\githome/lean-parquet/tree/37e96f3da6a4a5e53770e781884398dc962c0303}{\texttt{lean-parquet}
at \texttt{37e96f3da}},
\href{\githome/lean-apache-arrow/tree/820932ae8be8b2901b7ad816e5bc03951f316969}{\texttt{lean-apache-arrow}
at \texttt{820932ae8}} and
\href{\githome/LeanFactory/tree/a708d408e0693e8ad2d2c87f77b8b89f6cf98c81}{\texttt{LeanFactory}
at \texttt{a708d408e}}.
Use sibling checkouts at these revisions and Lean 4.35.0.
From the extracted paper, \code{python3 -S anc/clients.py ROOT}
builds the libraries, regenerates the six certificates used by
\scn{Scan} and checks the three complete clients. Here \code{ROOT}
is the parent of the checkouts. To run the measurements also install
the Parquet requirements in a Python environment. From the parent
of the checkouts, set \code{A} to the absolute path of the extracted
\code{anc} directory. The commands below regenerate the observations
and the join, then run the bounded enumeration.
\begin{lstlisting}
python "$\$$A/pruning.py" lean-parquet > measured.json
diff "$\$$A/pruning.json" measured.json
python "$\$$A/join.py" .
cd lean-parquet
T=$\$$(mktemp -d)
export LEAN_PATH="$\$$T:$\$$PWD/.lake/build/lib/lean"
lean --trust=0 --root="$\$$A" -o "$\$$T/Exact.olean" "$\$$A/Exact.lean"
lean --root="$\$$A" --trust=0 -o "$\$$T/Profiles.olean" "$\$$A/Profiles.lean"
leanchecker Exact Profiles
lean --trust=0 --run "$\$$A/Outcomes.lean"
\end{lstlisting}
The Parquet checkout supplies the control workload in
\code{scripts/test_groups_live.py}. Run the Arrow controls from its
checkout with \code{python tests/nested_diff.py}. This includes
an additional independent kernel replay of the recorded examples. The supplied join
driver runs \code{leanchecker} after generating the imported sample
modules. No engine or Python process is invoked by a Lean theorem.

The multi-group capture admits 2--32 nonempty groups and at most
256 rows with contiguous IDs. The unbounded theorems start at typed
data and do not prove completeness of a captured file, decoding of
Parquet or IPC bytes, accuracy of reported metrics, or faithfulness
of the SQL parser. In particular, agreement between the two measured
executions cannot reveal the exact reads of the full query. A failed
cast in the engine is an execution error outside the trace relation.
The mathematical clock function is total even on inputs on which
the engine can fail. The nested proof starts with decoded observations
and a supplied enrichment. It makes no claim that a two-column file
authenticates an external list column.

\section{Conclusion}
For this timestamp language, a lack of evidence for a skip has
two separable explanations. A coarse projection can forget a
correlation, or the interval itself can contain an absent match.
The grid removes the first ambiguity. The second persists even
under exact reasoning and gives a concrete reason to retain a group.
Preserving the original numbering then allows the same result to
govern child writes, including duplicate values and nested nulls.

\section*{Acknowledgment}
A generative AI tool (AI) drafted the manuscript and assisted with
the literature review, supplementary Lean proofs, experiments and
typesetting.

\end{document}